\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\dd}{\,\mathrm d}
\newcommand{\E}{\mathcal E}
\newcommand{\Zs}{\mathcal Z}

\newcommand{\D}{\mathcal D}
\newcommand{\B}{\mathcal B}
\newcommand{\C}{\mathcal C}

\newcommand{\EE}{\mathbb E}
\newcommand{\eps}{\varepsilon}
\newcommand{\ph}{\varphi}
\newcommand{\om}{\widehat\omega}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\PV}{\operatorname{PV}}

\newcommand{\la}{\lambda}

\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\rank}{rank}
\newcommand{\Prb}{\mathbb P}
\newcommand{\Sig}{\Sigma_I}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Point counts and linear statistics for determinantal subsets of Cauchy matrices}
\author{Sultan Zhanakhmetov\\[2pt]
\small\href{mailto:sultan.zhanakhmetov@gmail.com}{\texttt{sultan.zhanakhmetov@gmail.com}}\\[-1pt]
\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID: 0009-0001-4191-7689}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We study random subsets sampled in proportion to weighted principal minors of a Cauchy matrix. For an analytic grid with one regular free interval, we tune the activity to an interior density. The count approaches a moving discrete Gaussian in total variation. After an explicit correction for the realized count and the diagonal weight, analytic linear statistics converge jointly to an independent Gaussian vector. A single elliptic parameter gives the local eigenvalue ratio, the quadratic coefficient in the count law through its logarithm, and the multipliers of the conditional covariance in equilibrium coordinates. We identify this covariance with the planar two-point function of the $O(2)$ model. A finite-dimensional commutator bound permits smooth weights and gives a conditionally centered extension to $C^1$ tests on grids separated from zero. The proof uses the fixed-mass asymptotics and source estimates of an earlier paper on central eigenvalues (Hexagon 2612.09815).
\end{abstract}

\section{The joint law}
A principal minor rewards separation of the selected points. Indeed, for $L_{ij}=b_i b_j/(x_i+x_j)$ the Cauchy identity gives
\[
 \det L[I,I]=\prod_{i\in I}\frac{b_i^2}{2x_i}
 \prod_{i<j,\ i,j\in I}\left(\frac{x_i-x_j}{x_i+x_j}\right)^2.
\]
The count fluctuates on the scale of single integers in the regime considered here. A change of one in the count also produces a nonvanishing shift in a typical linear statistic. We compute both effects with the same normalization.

\subsection{Grid and equilibrium}
We use the hypotheses and notation of \cite[Section 1]{Z}. Fix $0<q<1$ and index nodes from zero to $n-1$.
\paragraph{(G) Grid.}
$\ph$ is real analytic on a neighborhood of $[0,1]$, with $\ph(0)\ge0$
and $\ph'>0$ on $(0,1]$. We assume the following bounds
for $s,t\in(0,1)$, $s\ne t$,
\[
 \ph(t)\ge ct^{\delta_0},\qquad
 \frac{|\ph(s)-\ph(t)|}{\ph(s)+\ph(t)}\ge c|s-t|,\qquad
 \frac{\ph'(s)}{|\ph(s)-\ph(t)|}\le C/|s-t|.
\]
Here $\delta_0\ge1$. Put
\[
 t_i=(i+1/2)/n,\quad x_i=\ph(t_i),\quad w_i=\ph'(t_i)/n,\quad
 \B_n=(\sqrt{w_iw_j}/(x_i+x_j)).
\]
Use $K_*(x,y)=2\log((x+y)/|x-y|)$ for positive arguments,
$K(s,t)=K_*(\ph(s),\ph(t))$, and $\E$ for the double integral of the
appropriate kernel against two measures, writing $\E(\nu)=\E(\nu,\nu)$.
For $0\le v\le1$, minimize $\E(\rho)$ among densities of mass $v$
between zero and one on $[0,1]$. Denote the minimizer by $\rho_v$ and put
\[
 U_v=K\rho_v,\quad S_\ph(v)=\max U_v,\quad
 F_v=\supp((1-\rho_v)\dd t),\qquad \eta_d=1-\rho_{1-d}.
\]
Throughout we identify densities with their measures when integrating.

\paragraph{(F) Regular free interval.}
For $v$ near $q$, $F_v=[l(v),u_+(v)]\Subset(0,1)$ with endpoints continuous in $v$.
On this interval $1-\rho_v$ is strictly below one and equals a positive
smooth factor times $\sqrt{(t-l(v))(u_+(v)-t)}$, including the one-sided
extensions of the factor. We require no analytic dependence on $v$.
Set $x_-=\ph(l(q))$, $x_+=\ph(u_+(q))$. Define $\omega_q$ on $F_q$ by
\begin{equation}\label{omega}
 \om=\ph_*\omega_q,\qquad
 \dd\om(x)=\frac{c_q\dd x}{\sqrt{(x^2-x_-^2)(x_+^2-x^2)}},
 \qquad \om([x_-,x_+])=1 .
\end{equation}

The endpoint $u_+(v)$ is $u(v)$ in \cite{Z}. We reserve $u$ for the equilibrium coordinate.

\paragraph{(W) Weight.}
Let $\chi(t)>0$ be smooth on $(0,1)$, with $\chi(t_i)$ and its inverse
bounded by a fixed power of $n$ up to a constant. Thus smooth positive
weights on the closed interval are allowed. Write
$\Lambda_\chi=\operatorname{diag}(\chi(t_i))$.

\subsection{One parameter and three laws}
Set $A=\Lambda_\chi\B_n\Lambda_\chi$. For a real bounded sequence $s=s_n$ let
\[
 z=\exp(nS_\ph(q)+s),\qquad
 \Prb(I)=\frac{z^{|I|}\det A[I,I]}{\det(1+zA)},\qquad
 \Sig(f)=\sum_{i\in I}f(t_i).
\]
Here $I$ ranges over all subsets, including the empty set. We call $z$ the activity.
We use the elliptic parameter convention
\[
 \mathbf K(m)=\int_0^{\pi/2}(1-m\sin^2 v)^{-1/2}\dd v,\quad
 \xi=x_-/x_+,\quad h_0=\frac{\mathbf K(\xi^2)}{\mathbf K(1-\xi^2)},\quad
 \varrho=e^{-2\pi h_0}.
\]
Let $u(x)=\om([x_-,x])$ with inverse $x(u)$. Write $f^\sharp=f\circ\ph^{-1}$ on the physical interval. Set
\begin{align}
 f_j&=2\int_0^1 f^\sharp(x(u))\cos(\pi j u)\dd u,\quad j\ge1,\qquad f_0=\omega_q(f),\nonumber\\
 \C(f,g)&=\frac14\sum_{j\ge1}j\,\frac{1+\varrho^j}{1-\varrho^j} f_jg_j .\label{cov}
\end{align}
For physical tests we omit the pullback and use the same symbol $\C$.
The series is continuous in the local $C^1$ norm by Parseval applied to the derivative. Put
\[
 c_n=nq+\frac{s+\log(2\pi)+2\omega_q(\log\chi)}{2\pi h_0},
 \qquad
 \pi_n(k)=\frac{\varrho^{(k-c_n)^2/2}}{\sum_{m\in\mathbb Z}\varrho^{(m-c_n)^2/2}}.
\]
The center parameter need not be the mean. Its fractional part matters even for the variance.

\begin{theorem}\label{main}
Assume (G), (F), (W). The following assertions hold uniformly for $s$ in any fixed bounded interval.
\begin{enumerate}
\item $S_\ph'(q)=2\pi h_0$. In decreasing eigenvalue order,
$\la_{k+1}(A)/\la_k(A)\to\varrho$ uniformly for $|k-nq|\le K_0$ with any fixed $K_0$.
\item The law of $|I|$ approaches $\pi_n$ in total variation.
\item For any fixed finite list of real analytic functions on $[0,1]$ form the vector with entries
\begin{equation}\label{center}
 Y_n(f)=\Sig(f)-n\rho_q(f)-(|I|-nq)\omega_q(f)-2\C(\log\chi,f).
\end{equation}
Given $|I|=k$, this vector converges in law to a centered Gaussian vector $Y$ with covariance \eqref{cov}, uniformly for $|k-nq|\le K_0$. For every bounded continuous $H$,
\begin{equation}\label{ind}
 \sup_{\|b\|_\infty\le1}
 \left|\EE[b(|I|)H(Y_n)]-\pi_n(b)\EE H(Y)\right|\longrightarrow0 .
\end{equation}
Here $b$ ranges over functions on the integers.
\end{enumerate}
\end{theorem}

\begin{remark}[Choice of the activity]
Let $|k-nq|\le K_0$ and
$z=(2\pi)^{-1}\exp\{nS_\ph(k/n)-2\omega_q(\log\chi)\}$.
Then $c_n=k+o(1)$ and
$\Prb(|I|=k)\to\bigl(\sum_{j\in\mathbb Z}\varrho^{j^2/2}\bigr)^{-1}$.
For the Hilbert grid at $q=1/2$ this limit is approximately $0.723$.
\end{remark}

For $f=1$ the residual is identically zero. Formula \eqref{ind} specifies independence without assuming convergence of the fractional part of $c_n$. Only the count is approximated in total variation. The parameter $\varrho$ determines the multipliers in \eqref{cov}. Evaluating them on a given test also requires the coordinate $u$.

\begin{corollary}\label{smooth}
If in addition $\ph(0)>0$, the conditional convergence and \eqref{ind} hold for $C^1[0,1]$ tests with residual
$\Sig(f)-\EE[\Sig(f)\mid |I|]$ and the same covariance.
\end{corollary}
For example, $\ph(t)=t$ gives $\B_n=H_{n,1}$ and $\ph(t)=c+t$ with $c>0$ gives a case of Corollary~\ref{smooth}. The grid families $t^j$ for positive integers $j$ and $C e^{ct}$ with $C,c>0$ also satisfy the free interval condition by \cite[Section 2]{Z}.

\subsection{Relation to previous work}
Petrov \cite[Proposition 1]{Pet} uses a Cauchy determinant for random strict partitions. The Bernoulli representation of a determinantal count is classical \cite[Theorem 7]{HK}. Gerhold and Zeiner \cite[Theorem 3.7]{GZ} obtain discrete normal limits for Kemp's distribution with geometric odds. Here the local ratio and the absolute center come from \cite{Z}, including the factor $2\pi$ for the chosen normalization of $z$.

Continuous logarithmic gases exhibit Gaussian fluctuations coupled to discrete fluctuations of filling fractions \cite{BG,BGK}. Ahn, Russkikh and Van Peski \cite[Theorem 1.9]{ARV} find a discrete Gaussian shift on a cylinder. In the radial planar gas of Ameur, Charlier and Cronvall \cite[(1.25)]{ACC}, the discrete parameter is the squared ratio of the gap radii. The same dependence appears here for an auxiliary annulus. See also Ameur and Cronvall \cite[Theorem 1.6]{AC}. In our setting the total number of points varies on a finite grid with a single free interval.

Forrester, Jancovici and T\'ellez \cite[(2.9), (4.2)--(4.5)]{FJT} study the interaction $-\log|\tanh((v-w)/2)|$ obtained from $K_*/2$ in logarithmic coordinates. Their infinite-line multiplier has a finite-interval counterpart below. The strip symbol is classical \cite[(3.4)]{CV}. Section~\ref{res} compares the full covariance with the planar $O(2)$ calculation of \cite{EK,MZ}. Our aim is to identify the joint law on the grid, including its weight and count corrections.

\section{The elliptic coordinate and the covariance form}
Write $a=x_-$, $b=x_+$ locally, $d=1-q$,
$\mu=\ph_*((1-\rho_q)\dd t)/d$ and $V=U_1\circ\ph^{-1}$, $W=V/d$. On the support the equilibrium equation gives
\begin{equation}\label{eq}
 W=K_*\mu+S_\ph(q)/d .
\end{equation}
We denote the analytic covariance form of \cite[Sections 6--8]{Z} by $\C_*$ until it has been identified with \eqref{cov}.

\begin{lemma}\label{strip}
In coordinate $u$ the potential of $\dd u$ on the segment is $2\pi h_0$, and for $j\ge1$,
\[
 K_*[\cos(\pi j u)\dd u]=\frac2j\tanh(\pi jh_0)\cos(\pi j u).
\]
\end{lemma}
\begin{proof}
Put $J=\int_a^b[(x^2-a^2)(b^2-x^2)]^{-1/2}\dd x=\mathbf K(1-\xi^2)/b$ by $x=a/\sqrt{1-(1-\xi^2)\sin^2 v}$. The analogous integral from zero to $a$ with the first factor reversed equals $\mathbf K(\xi^2)/b$ by $x=a\sin v$. A primitive starting at $a$ of
\[
 \frac{1}{J\sqrt{(z^2-a^2)(b^2-z^2)}}
\]
with positive branch along $(a,b)$ maps the first quadrant to a rectangle with base $0<u<1$ and height $h_0$. Indeed after squaring the independent variable this is the Schwarz--Christoffel integral with vertices $0,a^2,b^2,\infty$ and all angles $\pi/2$. The base is the slit, the top is the imaginary axis. The real axis outside the slit maps to the vertical sides. Reflection gives a cylinder of period two, hence an annulus of radii $e^{-\pi h_0}$ and one.

The right half-plane Green potential with kernel $K_*$ vanishes on the imaginary axis and satisfies $-\Delta K_*(\cdot,y)=4\pi\delta_y$. For a density $\psi(u)\dd u$ on the slit the pullback potential $B$ therefore satisfies
\[
 B(u,h_0)=0,\quad -\partial_v B(u,0)=2\pi\psi(u),\quad
 \partial_u B(0,v)=\partial_u B(1,v)=0.
\]
Indeed, reflection splits the flux equally. Testing against an even extension from the quadrant divides the full Dirichlet integral by two, and conformal invariance preserves this integral. The source measure is already in the $u$ coordinate. For the smooth modes here the physical density has at most inverse square root singularities. Its logarithmic energy is finite by H\"older's inequality, so the weak formulation has no endpoint masses and uniqueness follows by testing the homogeneous problem with its solution. For the constant mode the solution is $2\pi(h_0-v)$. For the $j$th cosine it is
\[
 B(u,v)=\frac{2\sinh(\pi j(h_0-v))}{j\cosh(\pi j h_0)}\cos(\pi j u).
\]
Taking traces proves both assertions.
\end{proof}

\begin{proposition}\label{diag}
For physical tests $F,T$ analytic near $[a,b]$, $\C_*(F,T)=\C(F,T)$ and $S_\ph'(q)=2\pi h_0$.
\end{proposition}
\begin{proof}
The inverse coordinate is analytic with even reflections at the endpoints, since the integral defining $u$ is locally an odd analytic function of the square root of distance with nonzero linear coefficient. Hence the cosine series of $T(x(u))$ decays exponentially. By Lemma~\ref{strip} the signed measure
\[
 \dd\nu_T=\sum_{j\ge1}\frac{jT_j}{2\tanh(\pi jh_0)}\cos(\pi ju)\dd u
\]
has zero mass and $K_*\nu_T=T-\om(T)$. By \cite[Lemma 6.1 and Section 7]{Z}, for $H=\mathcal R_1 F$,
\[
 F(y)-\om(F)=-\PV\int H(x)\partial_x K_*(x,y)\dd\mu(x),\qquad
 \C_*(F,T)=-\mu(HT').
\]
Integrate the first equation against $\nu_T$. The density of $H\mu$ lies in $L^3$ and that of $\nu_T$ in $L^{3/2}$. Extend by zero, truncate $|x-y|<\eps$ and use Fubini. The regular term $2/(x+y)$ is bounded, and for $-2/(x-y)$ the truncated Hilbert transforms converge in both dual spaces by the classical $L^p$ theorem. The distributional derivative of the potential equals $T'$ in the interior. Thus $\nu_T(F)=-\mu(HT')$. Orthogonality gives \eqref{cov} with the factor $1/4$.

By \cite[Lemma 10.2]{Z}, \eqref{eq} and constancy of $K_*\om$,
\[
 \C_*(W,W)=\mu(W)-\om(W)=\E(\mu)-\E(\om).
\]
For clarity, let $\mathcal F(r)$ denote the maximum of $r\nu(V)-r^2\E(\nu)/2$ over probability measures on the localized physical interval of \cite[Lemma 5.1]{Z}. For $r$ close to $d$ the optimizer is the normalized hole measure at mass $r$ by \cite[Lemmas 2.1 and 8.2]{Z}. The envelope derivative is $S_\ph(1-r)$ by \eqref{eq} at that mass. Lemma 8.2 of \cite{Z} gives the second derivative at $1/d$ of $v^2\mathcal F(1/v)$ as $\C_*(V,V)$. Thus
\[
 d^2\C_*(W,W)=2\mathcal F(d)-2dS_\ph(q)-d^2 S'_\ph(q).
\]
Since $\mu(V)=d\E(\mu)+S_\ph(q)$, the right hand side is $d^2(\E(\mu)-S'_\ph(q))$. Comparison and Lemma~\ref{strip} finish the proof.
\end{proof}

\section{Spectral ratios and the count}
Let $\Zs_{n,k}=[z^k]\det(1+zA)$. Theorem 1.1 of \cite{Z} gives
\[
 \log\la_k(A)=\log(2\pi)-nS_\ph((k-1/2)/n)+2\omega_q(\log\chi)+o(1)
\]
on fixed windows. Subtraction and Proposition~\ref{diag} give the spectral assertion. We need the same estimate for a ratio of coefficients.
\begin{lemma}\label{coeff}
Uniformly for $|k-nq|\le K_0$,
\[
 \log\frac{\Zs_{n,k}}{\Zs_{n,k-1}}=
 \log(2\pi)-nS_\ph((k-1/2)/n)+2\omega_q(\log\chi)+o(1).
\]
\end{lemma}
\begin{proof}
For $\log\chi$ analytic near $F_q$ this is the coefficient estimate in \cite[Section 10.2, proof of Theorem 1.1]{Z}. Approximate $\log\chi$ there by a polynomial and splice with a smooth cutoff supported in the interior, so that $\|\log(\chi/\chi_0)\|_\infty\le\eps$. The eigenvalues change by factors in $[e^{-2\eps},e^{2\eps}]$ by the min--max principle applied to the diagonal congruence (or to $A^{1/2}\Lambda_{\chi_0/\chi}^2 A^{1/2}$).
The ratio of elementary symmetric functions $e_k/e_{k-1}$ is increasing in each positive argument. In one variable $x$ it is $(a_k+xa_{k-1})/(a_{k-1}+xa_{k-2})$, where $a_j$ are the remaining symmetric functions, zero outside their range. The derivative has numerator $a_{k-1}^2-a_ka_{k-2}\ge0$ by Newton's inequalities. Homogeneity bounds the logarithmic change by $2\eps$. The predicted weight term changes by at most $2\eps$ as well. Take $n\to\infty$ first and then $\eps\downarrow0$.
\end{proof}

Write $p_n(k)=\Prb(|I|=k)$ and $k_0=\lfloor nq\rfloor$. Lemma~\ref{coeff} implies locally
\[
 \frac{p_n(k)}{p_n(k-1)}=z\frac{\Zs_{n,k}}{\Zs_{n,k-1}}
 =\varrho^{k-c_n-1/2}(1+o(1)).
\]
This is the ratio of the proposed probabilities up to relative $o(1)$. Both laws have decreasing ratios by Newton's inequalities and the explicit formula. For any fixed $B>0$ choose a fixed window about $k_0$ so that the outward ratios at both ends are less than $e^{-B}$ with room to spare for all bounded $s$ under consideration. The same bound holds beyond the window for large $n$. Dividing each law by its value at $k_0$ gives uniformly bounded central terms by finite products and geometric domination on both tails. The two relative sequences differ by $o(1)$ on each fixed window. Summation and normalization prove the total variation assertion and, in particular,
\begin{equation}\label{tails}
 \sup_{n,s}\EE e^{B\bigl||I|-nq\bigr|}<\infty,\qquad
 \inf_{|k-nq|\le K_0,s}p_n(k)>0
\end{equation}
for all sufficiently large $n$, choosing a larger tail exponent for the first assertion. The second bound refers to admissible integers. At $c_n=k-1/2$ the probabilities of $k$ and $k-1$ are asymptotically equal.

\section{Conditional fluctuations for locally analytic weights}
Suppose $\log\chi$ is analytic near $F_q$. Put $g=-2(\log\chi)^\sharp$, $F=f^\sharp$, $\ell=n-k$ and $b_k=k-nq$. For fixed real $v$,
\[
 \EE[e^{v\Sig(f)}\mid |I|=k]
 =\frac{\Zs_{n,k}(\chi e^{vf/2})}{\Zs_{n,k}(\chi)}
 =e^{v\sum_i f(t_i)}\frac{\D_{n,\ell}(g-vF)}{\D_{n,\ell}(g)} .
\]
The last identity uses complementary minors \cite[Lemma 3.1]{Z}. Explicitly $\D_{n,\ell}(T)$ sums over $\ell$ holes the products of $(x_i-x_j)^2/(x_i+x_j)^2$ over pairs and $v_i e^{T(x_i)}/(2x_i)$ over holes, where
\[
 v_i=\frac{4\pi^2}{w_i}\left(2x_i\prod_{j\ne i}\frac{x_i+x_j}{|x_i-x_j|}\right)^2 .
\]
By \cite[Lemma 4.3]{Z} the logarithm of each sum equals that of its localized continuous integral plus the same grid correction and $o(1)$. The integral uses the same pair factors and one-body measure $e^{nV(x)+T(x)}\dd x/(2x)$ with the common factorial normalization. The two sources are fixed and analytic near the support. The localization interval may be chosen common to both.
Since $nV=\ell W+b_kW$, the bounded sources relative to $\ell W$ are $b_kW+g-vF$ and $b_kW+g$. By \cite[Lemma 8.1, (8.1)]{Z}, the log ratio of integrals equals
\[
 -v\ell\mu(F)-vb_k\C(W,F)+2v\C(\log\chi,f)+\tfrac12 v^2\C(f,f)+O(\ell^{-1}).
\]
The source estimate is uniform on this bounded finite-dimensional family. By \cite[Lemma 10.2]{Z}, $\mu(F)-\C(W,F)=\omega_q(f)$. Using $\ell=nd-b_k$, $d\mu(F)=\int_0^1 f(t)\dd t-\rho_q(f)$ and the midpoint rule with summed error $O(n^{-1})$, we obtain
\[
 \log\EE[e^{vY_n(f)}\mid |I|=k]=\tfrac12 v^2\C(f,f)+o(1).
\]
The grid error allows only $o(1)$ here. Convergence of moment generating functions for each linear combination proves the conditional vector limit. The estimates apply to every sequence in the fixed window, giving the asserted uniformity.

\section{A finite commutator bound and smooth approximation}
\begin{lemma}\label{rank}
Let $L_{ij}=b_i b_j/(x_i+x_j)$ for arbitrary real $b_i$ and distinct positive $x_i$. Write $X=\operatorname{diag}(x_i)$, $x_{\max}=\max_i x_i$, $P=L(1+L)^{-1}$. Under the law of principal minors of $L$, put $V_I=\Var |I|$. Then
\[
 \rank[X^2,P]\le2,\qquad
 \|[X^2,P]\|_{\rm HS}\le 2\sqrt2\,x_{\max}^2 V_I.
\]
If $|\delta_i|\le\eps$ and $|\delta_i-\delta_j|\le\eps|x_i^2-x_j^2|$, then
\begin{equation}\label{vb}
 \Var\sum_{i\in I}\delta_i\le\eps^2(4x_{\max}^4 V_I^2+V_I).
\end{equation}
\end{lemma}
\begin{proof}
$L$ is a Gram matrix of $b_i e^{-x_i t}$ on the positive half-line. With $R=(1+L)^{-1}$ and $v=Rb$ we have $XL+LX=bb^\top$ and
\[
 [X^2,P]=R[X^2,L]R=(RXb)v^\top-v(RXb)^\top.
\]
Since $RX-XR=R(bb^\top-2LX)R$, we get
$RXb=(1-2P)Xv+(b^\top v)v$. The parallel component cancels. For vectors $w,v$ the squared Hilbert--Schmidt norm of $wv^\top-vw^\top$ is $2(\|w\|^2\|v\|^2-(w^\top v)^2)$. Now $\|1-2P\|\le1$ and
\[
 \|v\|^2=\tr(R^2bb^\top)=2\tr(XLR^2)
 =2\tr(XP(1-P))\le2x_{\max}\tr(P(1-P)).
\]
For $\Delta=\operatorname{diag}(\delta_i)$ the generating function is
$\det(1+(e^{t\Delta}-1)P)$ by the principal minor expansion. Two log derivatives at zero give
\[
 \Var\sum_{i\in I}\delta_i
 =\tr(\Delta^2 P)-\tr(\Delta P\Delta P)
 =\tfrac12\sum_{i,j}(\delta_i-\delta_j)^2P_{ij}^2+
 \sum_i\delta_i^2(P-P^2)_{ii}.
\]
Taking all $\delta_i=1$ gives $V_I=\tr(P(1-P))$, proving the norm bound. The first sum with its factor is bounded by $\eps^2\|[X^2,P]\|_{\rm HS}^2/2$, which proves \eqref{vb}.
\end{proof}

\subsection{Uniformity along the weight interpolation}
Apply the lemma to $L=zA$. Choose a smooth cutoff equal to one near $F_q$ with support in a fixed closed subinterval of $(0,1)$. Approximate $\log\chi$ there in $C^1$ by polynomials by approximating its derivative and integrating. Multiplying the difference by the cutoff gives a correction $\delta$ with $\log\chi+\delta$ analytic near $F_q$. Since $(\ph^2)'$ is bounded below on the cutoff support and $\delta$ vanishes off it, the approximation can be chosen to have
\[
 \|\delta\|_\infty\le\eps,\qquad
 |\delta(t)-\delta(t')|\le\eps|\ph^2(t)-\ph^2(t')|
\]
on the entire grid interval, by integration. Here $\ph^2(t)=\ph(t)^2$.
Use $\chi_\tau=\chi e^{\tau\delta}$, $0\le\tau\le1$, $\eps\le1$. Each eigenvalue $y_i(\tau)$ of $zA_\tau$ lies between $e^{-2\eps}y_i(0)$ and $e^{2\eps}y_i(0)$ as in Lemma~\ref{coeff}. For $r>0$,
\[
 \frac{ry}{(1+ry)^2}\le\max(r,r^{-1})\frac{y}{(1+y)^2}.
\]
Hence $\Var_\tau |I|\le e^{2\eps}\Var_0 |I|=O(1)$ by \eqref{tails}, uniformly in $n,s,\tau$ and the approximation. No uniform asymptotics over a family of analytic weights are needed.

The derivative of the probability of $I$ along the path is twice that probability times $\Sig(\delta)-\EE_\tau\Sig(\delta)$. Integration, Cauchy--Schwarz and \eqref{vb} bound the total variation distance of the two subset laws by
$\int_0^1\sqrt{\Var_\tau\Sig(\delta)}\dd\tau=O(\eps)$.
After conditioning on $|I|=k$ the bound increases by at most $2/p_n(k)$, uniformly bounded on the fixed window by \eqref{tails}. The deterministic correction in \eqref{center} changes by $2\C(\delta,f)=O(\eps)$ by \eqref{cov}. Testing against bounded Lipschitz functions, first take $n\to\infty$ for each approximant, then $\eps\to0$. This proves conditional convergence under (W). For \eqref{ind}, split at $\bigl||I|-nq\bigr|\le K_0$. Inside, use uniform conditional convergence and the total variation estimate for the count. Outside, \eqref{tails} gives an arbitrarily small error as $K_0\to\infty$. This completes Theorem~\ref{main}.

\subsection{Proof of Corollary~\ref{smooth}}
By (G) and $\ph(0)>0$, taking the diagonal limit gives $\ph'(t)\ge 2c\ph(t)$ in the interior. Thus $(\ph^2)'$ is bounded below on $[0,1]$. From \eqref{vb} and \eqref{tails}, uniformly in the window,
\[
 \Var(\Sig(f)\mid |I|=k)\le \frac{\Var\Sig(f)}{p_n(k)}
 \le C_{K_0}\|f\|_{C^1}^2.
\]
The first inequality follows by testing the conditional variance against the unconditional mean. For analytic $f$ the conditional residuals \eqref{center} are tight by the theorem. Their conditional means are bounded, since otherwise the variance bound and Chebyshev's inequality would contradict tightness along a subsequence. Their conditional second moments are therefore bounded. Uniform integrability and the centered Gaussian limit show that their means tend to zero, uniformly in the window. This permits exact conditional centering for analytic tests.

Approximate $f$ in $C^1$ by polynomials. The last bound applied to the difference controls the conditional $L^2$ error of the exactly centered statistics, and \eqref{cov} gives convergence of the limiting covariances. Linear combinations and the same window argument prove the corollary. This argument makes no assertion about an explicit order-one mean for arbitrary $C^1$ tests.

\section{Comparison with the planar two-point function}\label{res}
The following identifies the representation \eqref{cov} with the known $O(2)$ response. It also checks the normalization independently of the point-count calculation.

\begin{proposition}
Write $a=x_-$, $b=x_+$, $R(p)=\sqrt{(p^2-a^2)(p^2-b^2)}\sim p^2$ off the two symmetric cuts, and $g_p(y)=y/(p^2-y^2)$. Let $m=1-a^2/b^2$, $d_0=b^2\mathbf E(m)/\mathbf K(m)$ with $\mathbf E(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2 v}\dd v$. Then
\[
 \C(g_p,g_w)=
 \frac{a^2+b^2-2d_0-(p^2+w^2)
 \left[1-\left(\frac{R(p)-R(w)}{p^2-w^2}\right)^2\right]}
 {8R(p)R(w)} .
\]
The removable cases are taken by continuity. This is \cite[(3.43) and footnote 2]{MZ}, with the sign correction there to \cite[Section 4.2.2]{EK}.
\end{proposition}
\begin{proof}
Extend the form bilinearly. For fixed $w>b$ the left side is
$H(p)=\int g_p(y)\dd\nu_{g_w}(y)$ by Proposition~\ref{diag}. Differentiating the potential on the open cut gives $-4\PV H(x)=g_w'(x)$, with principal value understood in the integral. Thus
\[
 H_+(x)+H_-(x)=-\frac{x^2+w^2}{2(x^2-w^2)^2},
 \qquad \oint_{[a,b]}H(p)\dd p=0 .
\]
The period follows from zero mass and the residue $1/2$. These are \cite[(4.24),(4.26)]{EK}. The density in the proof of Proposition~\ref{diag} is analytic times an inverse square root at each endpoint. Consequently its Cauchy transform has at most inverse square root growth there, as follows by subtracting the analytic numerator at the evaluation point and using the arcsine transform. Among even solutions decaying as $O(p^{-2})$ with this endpoint bound, uniqueness follows by multiplying the difference by $R$. The product continues through the cuts, is bounded at the endpoints and at infinity, and hence is constant. The period of $1/R$ around the positive cut is nonzero.

The displayed candidate is regular at $p=\pm w$ and has the prescribed boundary sum since $R$ changes sign. To check the period rewrite it as
\[
 \frac{1}{4R(w)}\left[\frac{p^2-d_0}{R(p)}
 -\frac{d}{dp}\frac{pR(p)}{p^2-w^2}\right]
 -\frac{p^2+w^2}{4(p^2-w^2)^2}.
\]
Only the first term can contribute, and $\om(x^2)=d_0$ by $x=b\sqrt{1-m\sin^2 v}$. This proves the identity, extended in $w$ by analyticity. For any analytic test $F$ the identity $F(y)=(\pi i)^{-1}\oint F(p)g_p(y)\dd p$ on a small positive contour enclosing just $[a,b]$ recovers the full form by two integrations. Continuity in the $C^1$ norm justifies this operation.
\end{proof}

\section{Numerical checks}
These computations illustrate the limits. They do not enter the proofs.
For the Hilbert grid with $q=1/2$, $s=0$ and $\chi=1$, we obtain $S_\ph(q)\simeq 1.23333017$ and $S'_\ph(q)\simeq 3.31881612$. We computed the level at the right endpoint by subtracting the hole potential from the full potential. Changing the quadrature resolution gave agreement to ten decimal places. The count probabilities were obtained by convolving Bernoulli laws with success probabilities $z\la_i/(1+z\la_i)$, using the factorization of $\det(1+tzA)/\det(1+zA)$. For the discrete normal we retained integers from $-40$ to $n+40$.
\begin{center}
\begin{tabular}{lrrrr}\toprule
$n$&12&24&36&48\\\midrule
Total variation distance&0.028995&0.014933&0.010061&0.007587\\\bottomrule
\end{tabular}
\end{center}

The next table uses $k=nq$, $f(t)=t$. We compare the conditional variance at unit weight with \eqref{cov}, and the difference of conditional means between $\chi(t)=e^{t^2}$ and unit weight with $2\C(t^2,t)$. These tests and weights are analytic, so convergence of conditional moments here also follows from the moment generating functions in Section 4. We evaluate moments by differentiating principal-minor sums in the eigenbasis, using high precision for diagonalization. Endpoints are obtained from the two free-interval conditions and the series is evaluated by a discrete cosine transform.
\begin{center}
\small
\begin{tabular}{@{}lrrrrrrr@{}}\toprule
& &\multicolumn{3}{c}{Conditional variance}&\multicolumn{3}{c}{Weight shift}\\
\cmidrule(lr){3-5}\cmidrule(lr){6-8}
$\ph(t)$&$q$&24&48&Formula&24&48&Formula\\\midrule
$t$&$1/2$&.041143&.041008&.040964&.096366&.096150&.096137\\
$1+t$&$1/4$&.059611&.059276&.059166&.119975&.119557&.119568\\
$t^2$&$3/4$&.022521&.022480&.022467&.059141&.059071&.059056\\
$t$&$1/4$&.062332&.061148&.060807&.132079&.129712&.128833\\
$1+t$&$3/4$&.026668&.026652&.026646&.057655&.057979&.058325\\
$t^2$&$1/2$&.046582&.046350&.046276&.109337&.108719&.108434\\\bottomrule
\end{tabular}
\end{center}
For $H_{36,1}$ and $k=18$, the conditional variance of the statistic with $f(t)=e^t$ is approximately $0.14040115$. A symmetric second difference of the log moment generating function at step one gives $0.140397$ to six decimals. The table uses direct moment calculations.

\paragraph{Use of AI.}
OpenAI ChatGPT and Anthropic Claude were used extensively in developing and checking the mathematical arguments, drafting the manuscript and preparing the numerical code.

\end{document}